\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,graphicx}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\begin{document}
\begin{center}
{\small PREPRINT \quad 24 DECEMBER 2026}\\[10pt]
{\LARGE\bfseries When to commit to a calibration design\\[4pt]}
{\large Sharp constants at a fold with shared and varying input errors}\\[9pt]
Atsuo Sadahiro
\end{center}
\begin{abstract}
An unknown sample is observed through two responses, one with a fold. Before observing the sample, we can calibrate the second response at a fixed number of inputs. Each input carries a common bias and a separate bounded error. We derive the leading minimax absolute error when the ratio of the two vanishing radii tends to a positive finite limit. With a fixed budget of $m\ge3$ calls, all commands after the second can be chosen together without changing the leading error. For a quadratic family we quantify the transition as the range of the stationary input shrinks on the scale of the call-specific error. When the stationary input is independent of phase, committing after one reply gives the same leading error as committing before any reply. We determine the unique limiting fixed design up to permutation. As the ratio increases, the adaptive coefficient becomes constant while the fixed coefficient eventually grows linearly. When the stationary input is constant, a fixed design attains the adaptive coefficient exactly for bias-to-error ratios at most $m/(m-1)$. The lower bounds allow discontinuous decision rules.
\end{abstract}
\section{Experiment and main results}
We use the experiment of \cite{p2}. Here the only design variable at a call is a scalar input. We measure the radius of the sample coordinate after two further exact observations. In \cite[Theorem 1]{p2}, the number of calls is fixed and the sharp coefficient is obtained when the bias radius dominates the individual radius. For comparable radii that theorem gives the order of the error. Here we determine its coefficient and ask how many replies must be available before committing to all remaining commands.

The position of the response minimum is central to both questions. If it is known in advance, the first call can help cover the entire range of possible shifts. When the minimizing input varies with phase, an adversary can often choose a phase for which the first call is far from the minimum on the scale of the errors. Section~\ref{example} quantifies this distinction for a smooth quadratic family.

\paragraph{Relation to earlier work.}
Pronzato and Walter \cite{pw} minimize the volume of a feasible parameter region. Our criterion is the worst radius of one sample coordinate after the two final readings. The two-stage construction of \cite[Eq.~(9)]{gm} shares initial decisions across scenarios and allows subsequent redesign. We compare infima over all deterministic rules subject to a deadline. Ramdas et al.\ \cite[Theorems 1--3]{ram} analyze threshold learning under random perturbations of queried positions. Here one deterministic displacement persists throughout the record. The entropy bounds of \cite[Theorems 2--3]{krieg} allow broad classes of information maps. In our experiment the response function is prescribed and only its input is chosen.

Let $I=[A,B]$ and $H$ be nondegenerate compact intervals. For $(s,h)\in I\times H$, observe $f(s),g(s,h)$ exactly after $m$ calls. Call $i$ at $a_i\in[A+c+r,B-c-r]$ returns
\[
 g(a_i+w+e_i,h),\qquad |w|\le c,\quad |e_i|\le r.
\]
The same $w$ enters every call. Neither error enters the final observations. Commands may depend deterministically on all earlier replies, with no regularity assumption. Write $M_m$ for the infimum over policies and estimators of the worst absolute sample error. For $M_m^{[j]}$ all commands after call $j$ must be fixed upon receiving its reply. The case $j=0$ fixes all commands in advance. Thus $j$ counts observed replies, and several calls can belong to a single batch. Every estimator can use the entire record.

Assume $f,g$ are $C^2$ on neighborhoods. The function $f$ is strictly monotone on each side of a strict interior extremum $s_0$ with no other stationary point. Uniformly in $h$,
\[
 \max(|f(s)-f(t)|,|g(s,h)-g(t,h)|)\ge\lambda |s-t|,\qquad \lambda>0.
\]
Assume $|g_h|\ge\beta>0$, $|g_s|\le M$ and that $g(\cdot,h)$ has just one stationary point, an interior nondegenerate minimum $b(h)$. Require $M\|b'\|_\infty<\beta$. For some $d_0\ge c+r$, two commands in $[A+d_0,B-d_0]$ lie strictly more than $d_0$ to the left and right of the full range of $b$, respectively. Put
\[
 G=g(b(h),h),\quad \gamma=\tfrac12g_{ss}(b(h),h),\quad
 S=\left|\frac{g_h(s_0,h)}{g_s(s_0,h)}\right|,\quad
 C=\frac{S\gamma}{2|G'|},\quad C_*=\max_H C.
\]
The separation assumption gives $|g_s(s_0,h)|\ge\lambda$. All limits have fixed $m\ge3$, $r\downarrow0$, $c/r\to\rho\in(0,\infty)$. Let $k=m-2$, $n=k+1$, $\ell=\min(1,\rho)$. Define $X$ as the largest $x\in[0,\min(\rho/m,1/k)]$ with
\begin{equation}
 (1+\rho-(k+1)x)^2\ge(1+x)^2+(\rho-x-1)_+^2. \label{root}
\end{equation}
The difference decreases strictly. Evaluation at the right endpoint gives
\[
 X=\begin{cases}
 \rho/m & \rho\le m/(m-1),\\
 \text{smaller root of } ax^2-b_1x+4\rho-1=0 & m/(m-1)<\rho<1+2/k+1/(2k^2),\\
 1/k & \rho\ge1+2/k+1/(2k^2),
 \end{cases}
\]
where $a=k(k+2)-1$, $b_1=2(k\rho+k+3)$. In the middle interval $\rho-X>1$.

\begin{theorem}[Adaptive coefficient]\label{adaptive}
For $a_0\in I$ put $P_{a_0}=\operatorname{int}_H\{h:b(h)=a_0\}$ and $\eta=b'(h)g_s(a_0,h)/g_h(a_0,h)$. Write $\eta_+=\max(\eta,0)$, and similarly for other positive parts. Set
\[
 R_0=\min\left\{\frac{(1+\eta)\rho+|\eta|}{n+2k\eta_+},\frac{\ell}{k}\right\},\qquad
 R=\begin{cases}X& h\in P_{a_0},\\ R_0& h\notin P_{a_0}.\end{cases}
\]
Then
\[
 \lim M_m/r^2=\lim M_m^{[2]}/r^2
 =\min_{a_0\in I}\max_{h\in H}C(h)(1+R(a_0,h))^2 .
\]
\end{theorem}
At $b(h)=a_0$ we have $X\le R_0$. For fixed $h$ the continuous ordinary expression can drop at one $a_0$, so the supremum over phases is lower semicontinuous in $a_0$. For fixed $a_0$ the phase expression is upper semicontinuous. Both extrema exist.

\begin{theorem}[Early commitment]\label{fixed}
Suppose $b(h)\equiv b_0$. Let $\alpha=\sqrt{m/(m-1)}$ and $\rho_b=2m(1+\alpha)$. Then
\[
 \lim\frac{M_m^{[0]}}{C_*r^2}=\lim\frac{M_m^{[1]}}{C_*r^2}=Q=
 \begin{cases}
 (1+\rho/m)^2&\rho\le m,\\
 4(\sqrt{1+(m-1)(\rho+1)}-1)^2/(m-1)^2&m<\rho\le\rho_b,\\
 4(\rho/\alpha-1)/(m-1)&\rho>\rho_b.
 \end{cases}
\]
Let $D=\rho/m$ for $\rho\le m$ and $D=Q/4$ otherwise, and $L=2(m-1)D$. The sorted coordinates $(a_i-b_0)/r$ of any asymptotically optimal fixed design converge to $-L/2+2D(i-1)$, $1\le i\le m$. These coordinates attain the coefficient.
\end{theorem}
\begin{corollary}
For constant $b$, the earliest commitment deadline attaining the adaptive coefficient is zero for $\rho\le m/(m-1)$ and two otherwise.
\end{corollary}
\begin{proof}
Choosing $a_0=b_0$ gives normalized coefficient $(1+X)^2$. Other choices have $\eta=0$ and $R_0\ge X$. Above the first threshold $X<\rho/m$. For $\rho>m$ use $Q>4\ge(1+X)^2$. The adaptive construction below fixes the first two commands in advance in the constant case.
\end{proof}

\section{Common records}
For fixed replies the commands are fixed. The feasible states form a compact set, and the midpoint of the extreme feasible samples achieves half their diameter. We recall the local argument of \cite[Lemma 2]{p2}. Equal sample readings imply $|s_1-s_2|\le\|g_h\|_\infty|h_1-h_2|/\lambda$. Distinct equal-$f$ samples straddle $s_0$, so for coalescing phases at $h_0$ their half-gap is at most $(S(h_0)/2+o(1))|h_1-h_2|$ by first-order expansion. Conversely, prescribe half-gap $z$ and phase center $h_c$ tending to an interior phase. Solve $f(y+2z)=f(y)$ by a sign change on $[s_0-2z,s_0]$, then solve $g(y,h_c+v)=g(y+2z,h_c-v)$. The difference has derivative of magnitude at least $2\beta$, and $2|v|=(2/S(h_c)+o(1))z$.

For $z=C(h_0)qr^2$ the two stationary values are $G(h_c)\pm\gamma(h_0)qr^2/2+o(r^2)$. The target is $b(h)-w$. In common coordinates centered near the minimum and scaled by $r$, let $p$ denote the command and $t,u$ the targets of the lower and higher stationary values. Subtract the lower stationary value and divide by $\gamma(h_0)r^2$. At finite limiting coordinates the reply intervals converge to
\begin{equation}
 B(p,t)=[(|p-t|-1)_+^2,(1+|p-t|)^2],\qquad q+B(p,u). \label{bands}
\end{equation}
A common interior point gives an actual common reply for small $r$. Conversely, if some command is within $(R+o(1))r$ of the lower target, the stationary value gap is at most $\gamma(h_0)(1+R)^2r^2+o(r^2)$, yielding sample radius coefficient $C(h_0)(1+R)^2$.

At divergent scaled commands, targets of diameter strictly below two admit a common reply by aligning inputs at their midpoint. This leaves a fixed fraction of $r$ as slack. Compactness and nondegeneracy imply $|g_s(y,h)|\ge c_0|y-b(h)|$ for some $c_0>0$. At distance $d_i$ with $d_i/r\to\infty$, correcting an $O(r^2)$ phase change uses $O(r^2/d_i)=o(r)$ of input slack.

\paragraph{Order of choices.}
For a lower bound take policies within $o(r^2)$ of optimality along a lower-limit sequence. First pass to a subsequence with $a_1\to a_0$. At an interior $h_0$ prescribe $g(a_1,h_0)$ as first reply. This fixes the second command, or all remaining commands for deadline one. Pass to limits of the scaled commands in the extended real line. At later adaptive steps choose actual replies before extracting the next command subsequence. There are finitely many steps. The sample pair stays fixed, and each surviving target keeps its own common bias throughout. Separate phase tests can use different subsequences of the same lower-limit sequence with the same $a_0$.

\paragraph{Preserving the first reply on a constant interval.}
Take $h_0$ interior to a phase interval with $b=b_0$ and use coordinates about $b_0$. If the first scaled command is finite and $J$ is a common interior point of the limiting bands, choose
\[
 h_c=G^{-1}\big(g(a_1,h_0)+\gamma(h_0)r^2(q/2-J)\big).
\]
Then $h_c=h_0+O(r^2)$ and the prescribed reply lies strictly inside every actual band. If the first scaled command diverges and the targets have diameter below two, use their midrange $z_0$ and solve $g(a_1-z_0r,h_c)=g(a_1,h_0)$. The center moves by $O(r)$ and the previous slack argument applies. Interior targets correspond to admissible biases even when $c/r$ only converges to $\rho$.

\section{Adaptive design and lower bound}
Use the minimizing $a_0$ and project $a_0-(\rho-X)r$ to the allowed command interval. From the first reply choose any feasible representative phase. The phase diameter is $O(r)$ by monotonicity in phase. Use the constant-interval rule precisely when the representative belongs to $P_{a_0}$. There $b'=0$ at the representative, so uniform continuity gives $b=a_0+o(r)$ throughout the feasible set, even across a boundary. A limit from the ordinary branch stays in the closed complement. For a sequence approaching a boundary from within a constant interval, use $X\le R_0$.

These asymptotic instructions specify a policy for each prescribed limiting ratio. Select representatives and resolve ties by a fixed deterministic rule. All local commands are feasible for sufficiently small $r$ by the anchor margins. Arbitrary admissible choices on impossible histories complete the policy.

\subsection{Ordinary branch}
Write the first reply as $g(a_1,h_c)$ using a local extension at endpoints. Set $v=(w+e_1)/r$. Implicit differentiation gives $b(h_v)=b(h_c)-\eta vr+o(r)$ for compatible phases. In coordinates about $b(h_c)$, limiting targets lie in
\[
 J_v=[l_v,u_v]=-\eta v-[\max(-\rho,v-1),\min(\rho,v+1)].
\]
Its half-length is $t_v=\min(\ell,(\rho+1-|v|)/2)$. For $0<x<\ell/k$ the condition $t_v>kx$ defines the connected interval $|v|<\rho+1-2kx$. Over it,
\[
 E(x)=\sup u_v=-\inf l_v=(1+\eta)\rho+|\eta|-2k\eta_+x .
\]
Here the interval formula follows by intersecting $w/r\in[-c/r,c/r]$ with $[v-1,v+1]$ and subtracting the result from the scaled minimum shift. More precisely, for a sequence with $v_r\to v$, any feasible limiting target belongs to $J_v$. Every interior choice used below has strict slack in both bounds. To compute the supremum, observe that $u_v=\min(\rho-\eta v,1-(1+\eta)v)$ has its maximum at the kink $1-\rho$ or in the limit at the left endpoint, since $|\eta|<1$.

Evaluate $R_0$ at the representative. Below the cap $\ell/k$ put the second command at $b(h_c)-kR_0r$. This localizes the phase to diameter $O(r^2)$ by quadratic expansion. If $a_0\ne b(h)$ at the limiting phase, the first input derivative stays away from zero and the diameter of $v$ is $O(r)$. Indeed the first equality bounds $r|\Delta v|$ by a constant times $|\Delta h|$ once the input slope is bounded away from zero. The extreme limiting targets thus belong to a single $J_v$. If $t_v\le kR_0$ the remaining $k$ calls suffice. Otherwise $E(R_0)=nR_0$ and the second call is the first of the $n$ equal-cell centers of $[-nR_0,nR_0]$. At a limiting cap use $t_v\le\ell$. If $a_0=b(h)$, then $\eta=0$ and on this branch in the limit $nR_0=\rho$, so the same full grid works. To implement these limiting comparisons, minimize the covering radius of the actual feasible target hull with the second command retained and $k$ free commands. Compactness gives a minimizer. For any convergent subsequence of scaled endpoints, use the limiting centers as trial commands in scaled coordinates. The radius can increase by at most the maximum endpoint error plus the error of the retained center. These errors tend to zero. Applying this argument to a putative sequence violating the bound gives uniformity over feasible histories.

At the cap, for $\rho\le1$ probe the representative minimum to obtain phase diameter $O(r^2)$. For $\rho>1$ choose the opposite anchor relative to the representative minimum. If the first limiting input differs from the minimum, the two input derivatives have opposite signs along any segment between feasible explanations. The two differences $\Delta w+\Delta e_i$ then have opposite signs and magnitudes at least $\beta|\Delta h|/M$ for unequal phases. Hence $|\Delta w|+\beta|\Delta h|/M\le2r$, also for equal phases. If the first limiting input is the minimum, the first equality gives $\Delta h=o(r)$ and the anchor gives $|\Delta w|\le2r+o(r)$. In all cases divide the remaining hull of length at most $2\ell r+o(r)$ into $k$ equal cells.

\paragraph{Converse.}
Fix $a_0\ne b(h_0)$ and $0<x<R_0$, and put $q=(1+x)^2$. For any finite second coordinate $p$ some $J_v$ with $t_v>kx$ contains $n$ interior points more than $2x$ apart and more than $x$ from $p$. Otherwise for every such $v$,
\[
 p\in\bigcup_{j=0}^{n-1}[u_v-(2(n-j)-1)x,\ l_v+(2j+1)x].
\]
Indeed choose the largest $j\le n$ allowing $j$ points from the left, with $p>l_v+(2j-1)x$ for $j>0$. Outside the indicated union the remaining points fit from the right. An interval with its left endpoint above its right endpoint is empty. Successive intervals are separated by $2(t_v-kx)>0$. Their membership sets in $v$ are relatively closed, so connectedness forces one index throughout. For that index $j$, taking the supremum of the left endpoint and infimum of the right gives
\[
 E(x)-(2(n-j)-1)x\le p\le -E(x)+(2j+1)x.
\]
It follows that $E(x)\le nx$, contradicting $x<R_0$.

Use those points as low targets. Relative to the interval center, take the high target to be the projection of the second coordinate onto $[-x,x]$. Write $P$ for the centered coordinate. Every low distance exceeds both $x$ and $|P|-1$. With the projected high target its lower endpoint is $q+(|P|-x-1)_+^2\le\max(q,P^2)$, strictly below each low upper endpoint. All targets have diameter below two, giving the reverse comparisons and low-band intersection. Here and below a finite family of intervals with pairwise intersecting interiors has a common interior point, since its largest lower endpoint is strictly below its smallest upper endpoint. For divergent $p$ use $v=0$ and the central high target. The first equality is preserved by taking phase center $h_v$ solving $g(a_1+vr,h_v)=g(a_1,h_0)$ and adjusting each first input by $O(r^2)$, using strict slack in $J_v$. Specifically, for each target $T$ in the original $J_v$ take $w/r=-\eta v-T$ and initially $e_1=vr-w$. The phase pair about $h_v$ shifts each phase by $O(r^2)$, so the nonzero first input derivative allows the correction to $e_1$ alone. The true scaled targets converge to their assigned values. In later calls remove a nearest low point. Each pair midpoint is within one of the high target since it is within $t_v-x$ of the center. Thus the farther distance exceeds $x+(|p-u|-1)_+$ for high target $u$ and current command $p$. All remaining bands share an interior point. After $k$ more calls a low point survives. Let $x$ increase to $R_0$. Continuity extends the bound to the closure of $\{b\ne a_0\}$.

\subsection{Constant intervals}
For $\rho\le m/(m-1)$ complete the $m$ equal-cell centers of $[-\rho,\rho]$ about $a_0$ in scaled units. At the upper cap $X=1/k$, the first call already gives phase diameter $O(r^2)$. An anchor now confines the bias to diameter $2r+o(r)$, so $k$ centers suffice.

In the middle regime use $A_0=\rho-X$, $q=(1+X)^2$, and scaled commands $-A_0$ and $+A_0$, respectively. From replies $Y_\pm$ let $d_\pm=(Y_\pm-G_{\max})/(\gamma r^2)$, where $G_{\max}$ is the largest compatible stationary value after both replies and $\gamma$ uses the representative phase. Both scaled residuals are nonnegative and uniformly bounded because all relevant inputs are within $O(r)$ of the minimum. Put
\[
 l=-A_0-1+\sqrt{q+d_-},\qquad u=A_0+1-\sqrt{q+d_+}.
\]
For a maximizing target $V$, $d_\pm\ge(|\pm A_0-V|-1)_+^2+o(1)$. By even convexity of $\sqrt{q+(|s|-1)_+^2}$ and \eqref{root},
$u-l\le 2(A_0+1-\sqrt{q+(A_0-1)^2})+o(1)=2kX+o(1)$.
A final scaled stationary gap exceeding $q+\epsilon$ forces the lower target into $[l-o(1),u+o(1)]$ by the two upper band endpoints. Indeed, for its coordinate $T$ the two comparisons read $(1+|T\mp A_0|)^2\ge q+d_\pm+\epsilon+o(1)$. The alternatives beyond the outer ends are excluded by $|T|\le\rho+o(1)=A_0+X+o(1)$. Use $(l+u)/2+(2j-k-1)X$, $1\le j\le k$. One call would be within $X+o(1)$, a contradiction.

\paragraph{Converse.}
Fix $0<x<t<X$, $q=(1+x)^2$. We construct $k+1$ low targets and one high target $v$ surviving the first two calls. Require separation at least $2t$ among low points, width at most $2(k+1)t$, distances to $v$ below two and pair midpoints within $kt<1$ of $v$. These conditions pass to subsets. At each later finite scaled command remove a nearest low target. The farther-point argument above gives overlap with the high band. The remaining distances differ by at most $2kt$. Indeed if a pair is separated by more than $2kt$, it consists of the extreme points. The removed point then lies between them and the command lies at least $t$ inside both ends. The distance difference is at most the width minus $2t$. Hence all remaining bands have common interior. For a divergent command remove the near extreme, leaving diameter below two including $v$.

Sort the two limiting commands $p\le p'$ for geometry only. Let $B_0=(k+1)t$, $A_1=\rho-t>B_0$, and $W(z)=\{z+(2j-k)t:0\le j\le k\}$. Reflections are allowed.
\begin{enumerate}
\item If $p\ge B_0$, take $W(0),v=t$. Reflect for $p'\le-B_0$.
\item If $p\le-B_0$ and $p'\ge B_0$ with $p'<A_1$, take $y=p'-(k-1)t$, $W(y),v=y-t$. Reflect if only the left command has magnitude below $A_1$. If both magnitudes are at least $A_1$, use $W(0),v=0$.
\item Otherwise arrange $-B_0<p<B_0$. Put $i=\lfloor(p+B_0)/(2t)\rfloor+1$, $z=p+B_0-2it\in[-2t,0)$. If $p'=+\infty$ or $j=i+\lfloor(p'-p)/(2t)\rfloor\ge k+1$, take $W(z),v=z+t$.
\item In the remaining case $1\le i\le j\le k$, shift indices $i$ through $k$ of $W(z)$ by $\delta=p'-p-2(j-i)t\in[0,2t)$. Use $v=z+\delta/2$.
\end{enumerate}
All targets lie strictly inside $(-\rho,\rho)$ since $(k+2)t<\rho$ and in case 2 the shifted right end is $p'+t$. The unshifted grids have width $2kt$ and high offset at most $t$. Except for the centered choice in case 2, each finite command has nearest distance $d\ge t$ and distance to $v$ at most $d+(k-1)t$. Thus the high lower endpoint is at most $q+(d-t)^2<(1+d)^2$. In the centered exception use strict \eqref{root} at $t$ and monotonicity of $(1+s-kt)^2-(s-1)_+^2$ for $s\ge A_1$. In case 4 the half-width is $h=kt+\delta/2$ about $v$. Each command is at least $t$ inside both ends and its nearest distance is $t$. The high distance is at most $h-t\le kt$ and the low distances differ by at most $2h-2t\le2kt$. Pair midpoints are within $h-t$ of $v$. These comparisons give common interiors at both calls and all required subset conditions. Divergence occurs only with an unshifted grid. Preserving the first reply as above, we retain a pair after $k$ further calls. Let $x\uparrow X$ and approximate relative endpoints by interior phases. For each limiting first command this proves the lower bound at every interior phase in the two branches and, by approximation, at their boundaries. Taking the supremum over phases for this same first command, then minimizing over first commands, proves Theorem~\ref{adaptive}.

\section{Fixed designs and one-reply decisions}
Assume $b\equiv b_0$. For the upper bound use the grid of Theorem~\ref{fixed}. For the lower bound prescribe the first reply as in Section 2. All scaled commands are then determined. For clarity, the limiting spacing below refers to $p_i=(a_i-b_0)/r$. The interval to cover in this scale is $[-\rho,\rho]$. The two explanations may have different biases, each constant over all calls. A useful test takes the same target in both explanations. At distance $y$ the band width is
\[
 W(y)=(1+y)^2-(y-1)_+^2 .
\]
If the closed intervals of radius $D$ about the finite limiting commands fail to cover $[-\rho,\rho]$, some interior point has all widths strictly above $W(D)=Q$. Thus a gap $q>Q$ is feasible, with the divergent calls handled as in Section 2.

For $\rho\le m$, coverage requires exactly the grid, by total length. On the grid an interior midpoint between consecutive commands gives every $q<Q$. Conversely every lower target is within $D$ of a command, giving $q\le(1+D)^2=Q$.

For $\rho>m$, suppose the lower target is between consecutive commands on the proposed grid. Adding the two upper endpoint comparisons in \eqref{bands} and using convexity of $\sqrt{q+(|s|-1)_+^2}$ on the signed distances of the high target to the two commands gives
\[
 1+D\ge\sqrt{q+(D-1)^2},\quad q\le4D=Q .
\]
The remaining issue is an exterior target. Write $e=\rho-L/2$ for the margin at either end. When $m<\rho\le4m-1$, $1<e=\sqrt Q-1\le3$, so the nearest command alone bounds $q$ by $Q$.

\subsection{The two endpoint inequalities}
Consider $\rho>4m-1$. Let the lower target lie $s$ to the left of the first command in spatial order. Move the high target by $\delta$ to the right, allowing either sign. For $s>3$, $\delta\le s-1$, comparison at the nearest and farthest commands yields
\begin{equation}
 H(s,L,\delta)=(\delta-2)(2s+2L-\delta)\le q\le
 F(s,\delta)=(2+\delta)(2s-\delta). \label{ends}
\end{equation}
In fact, at a distance $y\in[s,s+L]$ the two endpoint differences are
\[
 (y-1)^2-(y-\delta+1)^2,\qquad (1+y)^2-(y-\delta-1)^2.
\]
They bound the scaled gap from below and above, respectively. When $\delta>2$ these conditions also suffice throughout the span, since the upper and lower bounds both increase with command distance. Strict inequalities give common interiors.

To bound $q>Q>16$ from above, $s>3$ is necessary. The grid has $s\le e<D$ as verified below. If $\delta>s-1$, the nearest inequality implies $\delta\le 2s+2<s+L+1$. Replacing $\delta$ by $s-1$ minimizes the high lower endpoint at the near command and increases or preserves the high upper endpoint at the far one, since $|s+L-\delta|\le L+1$. Only these two comparisons are needed. Now $F-H=8s-4\delta-2L(\delta-2)$, so
\[
 z(s,L)=\min\{s-1,\,2+4(s-1)/(L+2)\},\qquad
 q\le V(s,L)=F(s,z(s,L)).
\]
Indeed $F$ increases up to $s-1$ in its second argument. For $s>3$, $V$ increases strictly in $s$ since $z$ is positive and nondecreasing.

Solve $V(e,L)=Q$ with $L=(m-1)Q/2$. The first branch has $e=\sqrt Q-1$ and $(e-3)(L-2)\le8$. Equality occurs at $Q_b=4(1+\alpha)^2$, $e_b=1+2\alpha$, $\rho_b=2m(1+\alpha)$. In the other branch $F=H$ and substitution gives
\[
 Q=(z^2-4)L/2,\quad z=2\alpha,\quad
 e=\alpha+\frac{Q}{4(1+\alpha)},\quad
 \rho=\alpha(1+(m-1)Q/4).
\]
Here $z\le e-1$ exactly for $Q\ge Q_b$. In the first branch $D-e=(\sqrt Q-2)^2/4$, and in the second $e$ grows more slowly than $D$ from their values at the transition. Hence $e<D$. The grid upper bound follows from $V(s,L)\le V(e,L)$, also at the reflected end.

\subsection{Lower bound and uniqueness}
Assume $\rho>m$ and coverage holds. Since $2\rho>2(m-1)D$, every interval is needed. All commands are finite and consecutive gaps are at most $2D$. The actual span $L'$ is at most $L$. The two signed margins sum to $2\rho-L'\ge2e$. If neither exceeds $e$, both equal $e$ and every gap is $2D$. A common target at any interior gap midpoint yields every $0<q<Q$ since the minimum band width is $W(D)=Q$.

Otherwise reflect so the left margin exceeds $e$. Choose an interior lower target whose distance $s$ to the leftmost command lies strictly between $e$ and this margin. The leftmost command lies below $\rho$ by coverage. For $1<e\le3$ use $\delta=e-1$. At each command distance $y\ge s$,
\[
 (1+y)^2-(y-e)^2>(1+e)^2=Q.
\]
The reverse comparison is strict for a positive gap since $\delta\le2$. Thus some $q>Q$ is feasible at all calls.

For $e>3$, $V(s,L)>Q$. Choose $2<\delta<z(s,L)$ sufficiently close to $z$ that
\[
 \max\{Q,H(s,L,\delta)\}<q<F(s,\delta)
\]
for some $q$. This works over the entire actual span because $L'\le L$. Both targets are interior since $\delta<s$. The first reply can be preserved even though the two targets are more than two apart. In this construction all scaled commands are finite, so the correction for divergent commands is unnecessary. When all gaps $q<Q$ are feasible we let $q\uparrow Q$. The lower-limit subsequence has the same value for each interior phase test, so taking the supremum of $C(h_0)$ proves the lower bound for deadline one and hence for fixed designs. For a fixed design, any different limiting placement would give a strict gap $q>Q$ independent of the interior phase. Taking $C(h_0)$ close enough to $C_*$ contradicts asymptotic optimality. Compactness in the extended line gives convergence of the sorted coordinates. This proves Theorem~\ref{fixed}.

\section{Dependence on the stationary input}\label{example}
Consider $I=[-1,1]$, $H=[-1/2,1/2]$ and
\[
 f(s)=s^2,\qquad g_\epsilon(s,h)=h+(s-b_\epsilon(h))^2,\qquad
 b_\epsilon(h)=1/4+\epsilon h,\qquad 0\le\epsilon\le1/8 .
\]
The two sample difference quotients differ by $2b_\epsilon\ge3/8$, so $\lambda=3/16$ works. We can take $M=21/8$ and $\beta=1-M/8>M/8$. The anchors $\pm3/4$ work with $d_0=1/4$. Here $G(h)=h$ and $C(h)=1/(4b_\epsilon(h))+\epsilon/2$.

\begin{theorem}[A moving minimum at the error scale]\label{jump}
Let $c=r$ and denote the unrestricted error by $M_m(\epsilon,r)$. For each fixed $0<\epsilon\le1/8$,
\[
 \lim_{r\downarrow0} M_m(\epsilon,r)/r^2 =
 \left(\frac{1}{1-2\epsilon}+\frac{\epsilon}{2}\right)
 \left(1+\frac1{m-1}\right)^2 .
\]
If $\epsilon=\epsilon(r)\to0$ and $\epsilon/r\to\tau\in[0,\infty]$, then
\[
 \lim_{r\downarrow0} M_m(\epsilon,r)/r^2=(1+Y)^2,\qquad
 Y=\min\left\{\frac{1+\tau/2}{m},\frac1{m-1}\right\}.
\]
\end{theorem}
\begin{proof}
For positive fixed $\epsilon$ there are no constant intervals. At $\rho=1$, $R_0\ge1/n$ because its numerator is $1+2\eta_+$ and $n=k+1$. With $a_0=-1$ all $\eta$ are negative, giving equality. The maximum of $C$ occurs at $h=-1/2$.

Suppose now that $\epsilon\to0$. Any first call determines the phase to $O(r)$ uniformly, hence determines the minimum to $o(r)$. Also $C$ converges uniformly to one. If $Y=1/(m-1)$, cover the interval of radius $r$ about the estimated minimum by the remaining $m-1$ equal-cell centers. Otherwise use the first command $1/4+(m-1)Yr$. Relative to the true minimum its scaled coordinate is
\[
 p=(m-1)Y-(\epsilon/r)h\in[1-Y,-1+(2m-1)Y]+o(1).
\]
The radius-$Y$ interval around $p$ reaches the right endpoint of $[-1,1]$, and its left endpoint is at most $-1+2(m-1)Y+o(1)$. Place the remaining commands at scaled coordinates $-1+(2i-1)Y$, $1\le i\le m-1$, about the estimated minimum. Section 2 gives the upper bound. The bounds used there are uniform here by the displayed quadratic model.

For the reverse inequality fix $0<x<Y$ and put $q=(1+x)^2$. For any fixed interior phase $h_0$ take a symmetric phase pair as in Section 2, with sample half-gap $qr^2$. Explicitly, for samples $\pm qr^2$ use phases $h_0\pm v$ with
\[
 v=\frac{2b_\epsilon(h_0)qr^2}{1+2\epsilon b_\epsilon(h_0)} .
\]
The two sample readings coincide because the difference of the second readings is $2v-4b_\epsilon(h_0)(qr^2-\epsilon v)=0$. Also $2v/r^2\to q$. Target coordinates are measured from $b_\epsilon(h_0)$ and realized up to $o(1)$ by opposite signed bias offsets. For $x<1/m$ place $m+1$ low points inside $(-1,1)$ more than $2x$ apart and a high target at zero. The nearest-point removal argument of Section 3 works for all $m$ calls. No first reply has yet been prescribed.

It remains to consider $1/m\le x<Y$. We choose $h_0$ so the limiting first coordinate $p$ lies outside the following closed intervals:
\[
 [1-(2(m-j)-1)x,-1+(2j+1)x],\qquad 0\le j<m.
\]
Their lengths are $2(mx-1)$ and their gaps are $2(1-(m-1)x)>0$. For finite $\tau$ pass to a limit of $(a_1-1/4)/r$. If it is finite, varying $h_0$ over the interior sweeps an interval of length $\tau>2(mx-1)$, which cannot be contained in the union. An infinite limit already works. For $\tau=\infty$ take two distinct fixed interior phases. Their scaled first coordinates separate without bound, so along a subsequence one diverges.

For finite $p$ the packing argument of Section 3 with $J=[-1,1]$ and $m$ low points gives separation greater than $2x$ and distances from $p$ greater than $x$. Project $p$ onto $[-x,x]$ for the high target. All low targets survive the first call by the band comparisons there. For divergent $p$ use any such separated interior points and high target zero. In the quadratic model the input slope is twice the distance from the minimum, so the divergent-command correction is uniform. The remaining $m-1$ calls leave at least one low target. Let $x\uparrow Y$.
\end{proof}

For this family the range of $b_\epsilon$ has length $\epsilon$. The loss of the first call as a covering point is complete at $\tau=2/(m-1)$. Thus the fixed-positive-slope coefficient followed by $\epsilon\downarrow0$ differs from the coefficient for $\epsilon=0$. The calculation uses $c=r$ and the particular phase dependence above.

\section{Consequences and scope}
For $b$ constant, the normalized adaptive coefficient is $(1+1/(m-2))^2$ once $\rho\ge1+2/(m-2)+1/(2(m-2)^2)$. The fixed coefficient has eventual slope $4/\sqrt{m(m-1)}$. Both formulas concern a family of limits indexed by finite $\rho$. Taking $\rho$ large in this family does not establish a uniform fixed-design expansion along simultaneous paths $c/r\to\infty$.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$m$ & $\rho$ & Fixed or one reply & Two replies or adaptive & Ratio\\
\midrule
3 & 1.5 & 2.25000 & 2.25000 & 1.0000\\
3 & 2 & 2.77778 & 2.73834 & 1.0144\\
3 & 12 & 17.60770 & 4.00000 & 4.4019\\
3 & 14 & 20.86190 & 4.00000 & 5.2155\\
3 & 100 & 161.29932 & 4.00000 & 40.3248\\
4 & 2 & 2.25000 & 2.18328 & 1.0306\\
5 & $5/3$ & 1.77778 & 1.75468 & 1.0132\\
\bottomrule
\end{tabular}
\end{center}
The last column gives the early coefficient divided by the adaptive coefficient. At $m=3$ the value $4m-1=11$ marks the end of the simple construction with target displacement at most two. The change of coefficient formula occurs later, at $2m(1+\sqrt{m/(m-1)})$. Even there the first derivative is continuous. In inverse coordinates the two derivatives $d\rho/dQ$ coincide at $\alpha(m-1)/4$.

For the constant member of Section~\ref{example}, take $I=[-1,1]$, $H=[-1/2,1/2]$, $f(s)=s^2$ and $g(s,h)=h+(s-1/4)^2$. The two difference quotients differ by $1/2$, giving separation with $\lambda=1/4$. The anchors $\pm3/4$ work for $d_0=1/4$, and $C_*=1$. The table then gives the unnormalized leading coefficients directly.

\clearpage
\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{comparison.pdf}
\caption{Three calls and a constant stationary input. Panel A shows the two coefficients separating above $3/2$. The adaptive curve saturates at $7/2$. Panel B shows the fixed coefficient entering its linear regime at $6(1+\sqrt{3/2})$. Dotted lines mark branch boundaries.}
\end{figure}

\noindent\small \textbf{AI disclosure.} ChatGPT generated most of the manuscript, mathematical arguments and computational checks. Independent verification is pending.
\end{document}